\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,array,graphicx,booktabs,microtype}
\usepackage[margin=27mm,headheight=14pt,headsep=14pt,footskip=27pt]{geometry}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\definecolor{pine}{HTML}{145E57}
\definecolor{charcoal}{HTML}{171D20}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}

\newcommand{\panel}[1]{\par\smallskip\noindent{\color{pine}\sffamily\bfseries #1}\par\nobreak\smallskip\noindent}
\newcommand{\heading}[1]{\section*{\color{pine}#1}\noindent}
\makeatletter
\def\ps@paper{\def\@oddhead{\small\sffamily\color{pine}THE FAE FIREHOUSE\hfil MATHEMATICS\quad /\quad FIELD GEOMETRY}\let\@evenhead\@oddhead\def\@oddfoot{\footnotesize\sffamily\color{pine}Reading edition 01\quad /\quad 1 January 2027\hfil Two rims, one pin\quad /\quad \thepage}\let\@evenfoot\@oddfoot}
\makeatother
\hypersetup{pdftitle={Two rims, one pin: How the middle reading separates two triangular lattices},pdfsubject={Mathematics: reading edition},pdfauthor={}}
\begin{document}
\color{charcoal}
{\color{pine}\hrule height 1pt}\vspace{12pt}
{\fontsize{23}{27}\selectfont\bfseries Two rims, one pin\par}
{\sffamily\large\color{pine}How the middle reading separates two triangular lattices\par}
\medskip
\smallskip
{\small\textbf{Abstract.} A direction shared by two planar pictures need not represent the same integer displacement. We classify the twelve words with a prescribed length in each of three projections. They generate two triangular lattices in a parity module. Their sum has index four. At a common pin the middle projection forces a pair of lifted frames from opposite families to intersect only in an axial column. We also give a reconstruction criterion for a marked polygon template and distinguish it from a finite patch calculation.\par}
\medskip
\heading{A point with two descriptions}
When two six-spoke rims share a pin, is there a second lattice or merely another way of describing the first? Directions at either end of the following deformation give the same answer for both rims. The middle reading does not. We use the Hat, Spectre and Turtle names for readings of one monotile family at different times \cite{hat,spectre}. The word lattice defined here is an explicit model; it is not a claim that a monotile field is periodic.

\panel{One word, three lengths}
For $x,y>0$ with $x+y=1$ write $t=y/x$. For a word $w=(a,b,c,d)\in\Z^4$ put
\[
 P_{x,y}(w)=\tfrac12(ax+\sqrt3\,cy,\ \sqrt3\,bx+dy),\qquad D_{x,y}=\sqrt{x^2+y^2}.
\]
The readings Hat, Spectre and Turtle have $t=\sqrt3,1,1/\sqrt3$, respectively. A spoke has length $D_{x,y}$ at all three readings, using the \emph{same} word.

\begin{theorem}[The two families]
The spokes are precisely
\[
 (a,b,-sb,sa),\qquad s\in\{1,-1\},\qquad a^2+3b^2=4.
\]
There are six for each sign. For fixed $s$ they generate
\[
 L_s=\{(a,b,-sb,sa):a,b\in\Z,\ a\equiv b\pmod2\}.
\]
Each projected $L_s$ is triangular. In word space $L_+\cap L_-=\{0\}$.
\end{theorem}
\begin{proof}
Multiply the difference of squared lengths by $4/x^2$. The result is
\[
 A+Bt/\sqrt3+Ct^2,\qquad
 A=a^2+3b^2-4,\quad B=6(ac+bd),\quad C=3c^2+d^2-4.
\]
The end equations are $3A+B+C=0$ and $A+B+3C=0$. At the middle, $\sqrt3(A+C)+B=0$. Irrationality and integrality give $A+C=B=0$; subtracting the end equations gives $A=C$. Hence all three vanish.
\newpage
\panel{Completing the classification}
The vectors $(a,\sqrt3 b)$ and $(\sqrt3 c,d)$ have length two and are perpendicular. The second is one of the two quarter-turns of the first. Thus $(c,d)=(-sb,sa)$. Conversely each such choice annihilates the three coefficients. The possible pairs are $(\pm2,0)$ and $(\pm1,\pm1)$ with independent signs. This also proves the search bound $|a|,|d|\le2$, $|b|,|c|\le1$ before any finite enumeration.

The pairs $(2,0)$ and $(1,1)$ generate exactly the equal-parity pairs: the coefficients of $(a,b)$ in this basis are $((a-b)/2,b)$. The displayed parametrisation is additive. Its first projected basis vector is $(x,sy)$ and its second is the rotation of that vector through $60^\circ$. This proves the triangular assertion. Both signs on the same word force $a=-a$ and $b=-b$, proving the stated intersection.
\end{proof}

The first spoke has angle $s\arctan(t)$. The difference of the orientations is $120^\circ,90^\circ,60^\circ$ at the three readings. Modulo the $60^\circ$ symmetry of a rim, these differences are $0^\circ,30^\circ,0^\circ$. At the middle, the six directions of one rim bisect the gaps of the other.

\heading{The four translates}
Let $M=\{(a,b,c,d)\in\Z^4:a\equiv b,\ c\equiv d\pmod2\}$, where both congruences are modulo two. Write $J=L_+\oplus L_-$. The direct sum is in word space, not a claim about physical dimension.
\begin{proposition}
The homomorphism
\[
 \chi:M\longrightarrow(\Z/2\Z)^2,\qquad
 \chi(w)=\bigl(a+d,\ (a-b+c+d)/2\bigr)\pmod 2
\]
is onto, with kernel $J$. In particular $[M:J]=4$.
\end{proposition}
\begin{proof}
The second numerator is even on $M$. A splitting into $(u,v,-v,u)+(r,s,s,-r)$ necessarily has
\[
  (u,v)=\tfrac12(a+d,b-c),\qquad (r,s)=\tfrac12(a-d,b+c).
\]
The first bit vanishes exactly when all four halves are integers. The second tests that $u-v$ is even. Then $r-s$ is also even because $(u-v)-(r-s)=c+d$. Conversely a splitting in the two lattices passes both tests. The words $0,(2,0,0,0),(1,1,0,0),(0,0,1,1)$ give $00,01,10,11$ respectively.
\end{proof}

\newpage
\heading{What survives at a common pin?}
Take the common pin as origin. For each frame choose three equal horizontal spokes at mutual angles $120^\circ$ and lift each by the same unit height. The third horizontal vector is minus the sum of the first two. Use the first two as horizontal basis. An integer combination with coefficients $i,j,k$ has coordinates
\[
             (u,v,z)=(i-k,j-k,i+j+k).
\]
The height unit and vertical axis are common to the two frames; a reversal of all height signs is permitted. Horizontal basis vectors must be independent. For the third case below they must belong to the projected family lattices.

\begin{proposition}[Three intersection tests]
If the two sets of generators agree up to signs and permutation, the spans agree. If the second set is the height reflection of the first, the intersection has index three in both. In the middle reading, if the two frames use opposite families, the intersection consists exactly of the vertical displacements by three times an integer.
\end{proposition}
\begin{proof}
The first assertion follows by integral change of generators. In the chosen frame, $z-u-v=3k$. Conversely $k=(z-u-v)/3$ gives $i=u+k$ and $j=v+k$. Membership is exactly $z\equiv u+v\pmod3$.

In the reflected case we must also have $-z\equiv u+v\pmod3$. Together these require $z\equiv0\pmod3$ inside the first lattice. Reduction of $z$ modulo three is onto because the generator $(1,0,1)$ has image one. Its kernel is the intersection. Reflection gives the same index in the other frame.

In the middle reading the projection is injective on integer words. Indeed a word in the kernel has $a+\sqrt3c=0$ and $\sqrt3b+d=0$, forcing all four integers to vanish. Thus any common horizontal displacement has equal words in $L_+$ and $L_-$, so the displacement is zero. Independence in each frame forces $u=v=0$. The congruence now gives precisely $z\in3\Z$; every such height occurs in both frames by taking $i=j=k$ with the appropriate sign.
\end{proof}

\panel{Why the hypotheses matter}
At the end readings the projection is no longer injective on words. Equal directions alone give neither a shared origin nor a choice of height signs. One must compare the actual lifted generators to apply the first two tests. The index computation above does not classify arbitrary intersections of rotated three-dimensional lattices.

\newpage
\heading{Recovering a missing spoke}
Here is a finite use of the two signs. A pin is a chord endpoint. It is not a crossing in a drawing. Take only the unlabelled vertex words with $\chi=01$ in one registered depth-four patch. Write $R_s$ for the six spokes of sign $s$. For each retained point $p$ and $r\in R_s$ give one vote to $p-r$. The count at $O$ is exactly $|(O+R_s)\cap V|$ for the retained set $V$. The loop exhausts all centres with a hit. A five-hit centre has a unique absent spoke.

\panel{A reproducible orientation test}
For the following template, read headings modulo twelve. The first six step vectors in order are
\[
 (2,0,0,0),\ (0,0,1,1),\ (1,1,0,0),\ (0,0,0,2),\ (-1,1,0,0),\ (0,0,-1,1).
\]
The next six are their negatives. Begin at $P_0=0$, add the trial heading $h$ to each entry of the list
\[
                 0,10,1,3,0,2,5,7,4,6,6,8,11,9,
\]
and walk the resulting steps to obtain $P_1,\ldots,P_{14}$. The last point is the first. Put $O=(P_1+P_5+P_9)/3$, $X=P_{10}+P_0-P_{13}$. The twelve differences $X-O$ are distinct: the first two are the displacements below and increasing $h$ by two rotates both component planes by $60^\circ$. Each orbit has six elements, with different signs in the two families.
\[
              h=0:\quad (-1,1,-1,-1),\qquad h=1:\quad (-1,-1,-1,1).
\]
Consequently a matching gap determines the orientation. Translating the computed $O$ to the observed centre determines the ordered vertices. This is a conditional inference: a false positive ring in unrelated data would not certify a face.

\panel{Extent of the evidence}
In the specified patch, 14,003 retained words yielded 3,905 even and 496 odd poses. Intersecting all seven translated odd-corner constraints independently returned the same 4,401 poses. Comparing against the retained reference list gave no unmatched poses; the reconstructed union contained 28,006 vertices. These are observations on one calibrated data set, not an assertion about arbitrary halves or a proof of uniqueness of a tiling. The patch is not part of this source deposit.

\newpage
\heading{Checking the reconstruction}
The following pseudocode supplies a second test that does not construct rings or vote for centres. Here $V-v$ denotes the set of all differences $p-v$ with $p\in V$.
\begin{quote}\small
For each $h=0,\ldots,11$, construct the template $P_j(h)$ as above. Form
\[
 B_h=\bigcap_{j\in\{1,3,5,7,9,11,13\}} (V-P_j(h)).
\]
For each $b\in B_h$ emit the ordered polygon $(b+P_j(h))_{0\le j<14}$, together with its centre and $h$. Compare the resulting pairs of centre and heading with the five-vote output. Separately compare the anchor and heading against the reference list.
\end{quote}
For a fixed heading, every admissible translate must lie in each of the seven sets. Conversely every point of their intersection places all seven required corners in $V$. Thus this is an exhaustive test of that condition without using a list of candidate poses. It does not assume that every seven-corner match is a true face. The comparison against the reference is the separate finite check.

For example, at $O=(-1,-1,-1,-1)$ the gap $(2,0,0,-2)$ gives heading five. Inserting the missing point changes five votes to six. Deleting a present rim point gives four. A test accepting at least five would lose the gap information in the first control.

\panel{Verification and provenance}
In the Lean 4.35.0 development \texttt{TwoRims.threeProfiles} takes the split middle equation as a premise. The irrationality argument on page one supplies it. The decision \texttt{rayTable} checks the box $[-2,2]^4$, not all integers. The bounds above justify its size. The integer lemmas \texttt{productClass}, \texttt{heights}, \texttt{reflected} and \texttt{column} check the respective algebraic implications. The last assumes zero horizontal coordinates; injectivity at the middle supplies them. The finite patch was checked separately, not inside these lemmas.

Entile InStein supplied the construction and the question of a second lattice. Prop supplied the field; Einbow contributed the lift and pin registration. Zed developed the two-family argument. This reading edition follows the second working text. It asserts no identification of the endpoint comparison with the Trinity of Zeroth.


\begin{thebibliography}{9}\small
\bibitem{hat} D. Smith, J. S. Myers, C. S. Kaplan and C. Goodman-Strauss, \emph{An aperiodic monotile}, \href{https://arxiv.org/abs/2303.10798}{arXiv:2303.10798}.
\bibitem{spectre} D. Smith, J. S. Myers, C. S. Kaplan and C. Goodman-Strauss, \emph{A chiral aperiodic monotile}, \href{https://arxiv.org/abs/2305.17743v2}{arXiv:2305.17743v2}.
\end{thebibliography}
\end{document}